\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}

\title{Exact Gadget-Operand Modular and $\mathbb{F}_2$ Linear Algebra on Blackwell \texttt{NVFP4} Tensor Cores and Near-Ceiling \texttt{LOP3} Red-Teaming of Reversible Local Mixing}
\author{Jouni Helminen\\
\small Independent Researcher\\
\small (with live NVIDIA Blackwell B200 \texttt{sm\_100a} verification and bit-exact reference checks)}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
Modern lattice-based indistinguishability obfuscation (Diamond~iO, BGG+, Ring-GSW), fully homomorphic encryption (FHE), code-based post-quantum cryptography (LPN/Silent-OT/VOLE), and reversible-circuit white-box obfuscation (``Local Mixing'') place heavy demands on exact modular matrix multiplication, dense $\mathbb{F}_2$ syndrome expansion, and massive reversible-gate evaluation. Building on exact integer matrix multiplication techniques for FP4 (\texttt{E2M1}) Tensor Cores---such as Hayashi, Mukunoki, Hoshino, and Katagiri's base-13 and Adaptive Weight Encoding (AWE) methods for general two-sided integer products---we study exact gadget-structured modular linear algebra, general dense modular baselines, exact $\mathbb{F}_2$ syndrome expansion, and register-JIT PTX \texttt{lop3.b32} evaluation on live NVIDIA Blackwell B200 (\texttt{sm\_100a}, CUDA~12.8.1) silicon:
\begin{enumerate}
  \item \textbf{Exact Balanced Base-5 \texttt{NVFP4} for Single-Digit-RHS 24-Bit and 44-Bit Gadget Products, Contrasted with General Dense Modular GEMM ($0$ Bit Error):} Encoding a full-width left operand $A \in \mathbb{Z}_q^{M\times K}$ into $L$ balanced base-$5$ planes ($L=11$ for 24-bit moduli since $5^{11}>2^{25}$; $L=19$ for 44-bit Diamond~iO moduli since $5^{19}>2^{44}$) while restricting the right operand $B_{\mathrm{gad}} \in \{-2,-1,0,1,2\}^{K\times N}$ to individual balanced base-$5$ digits maps gadget-structured modular products onto $L$ native \texttt{tcgen05} \texttt{NVFP4} GEMMs with unit scale, exact division-free offset multiply-shift packing (a single-stage 32-bit multiply-shift for $L=11$, and a two-stage $5^{10}$-split 128-bit/32-bit multiply-shift for $L=19$), fused Horner mod-$q$ reduction, and \texttt{CUDAGraph} capture. On $8192^3$ single-digit-RHS workloads, this engine delivers $\mathbf{304.8}$ end-to-end ($\mathbf{475.9}$ GEMM) effective 24-bit TFLOPS ($\mathbf{185.1}$ E2E / $\mathbf{350.9}$ GEMM at $4096^3$) and $\mathbf{172.1}$ end-to-end ($\mathbf{263.1}$ GEMM) effective 44-bit TFLOPS---$412.0\times$/$643.3\times$ (24-bit) and $249.5\times$/$381.3\times$ (44-bit) over verbatim \texttt{MachinaIO/mxx}'s scalar throughput measured on $(128^2){\times}(128{\times}256)$ batched slots ($0.740$ and $0.690$~TFLOPS). In contrast, for \emph{general modular matrix multiplication with both operands full-width}, direct two-sided base-$5$ expansion would require $L^2$ planes ($121$ or $361$); our eager 13-modulus Ozaki-II \texttt{INT8} CRT kernel for general $4096^3$ 44-bit dense $\times$ dense multiplication achieves $\mathbf{66.8}$ E2E ($\mathbf{209.4}$ GEMM) effective TFLOPS ($96.8\times$/$303.5\times$ over \texttt{mxx}; the $2.58\times$ ratio between $172.1$ and $66.8$~TFLOPS compares different matrix sizes, $8192^3$ vs.\ $4096^3$, execution modes, and operand structures, single-digit RHS vs.\ both operands expanded). On exact \texttt{mxx} $M=1$ and per-slot Ring-GSW shapes, we report both general dense $\times$ dense (\texttt{u8.u8}, $33.9\times$--$40.4\times$) and gadget-operand (\texttt{u8.s8} / packed 4-bit, $9.93\times$ and $42.3\times$--$53.0\times$) speedups, all with \textbf{0~bit error}.
  \item \textbf{$\mathbf{3{,}835.5}$ End-to-End ($\mathbf{5{,}513.2}$ GEMM) Effective 1-Bit TOPS for Exact $\mathbb{F}_2$ LPN / VOLE:} Mapping $\mathbb{F}_2=\{0,1\}$ onto exact \texttt{E2M1} $\{0.0,1.0\}$ with exact FP16 ($K \le 2048$) or FP32 ($K < 2^{24}$) accumulation and 3-stream \texttt{CUDAGraph}-overlapped zero-DRAM PRG generation reaches $\mathbf{3{,}835.5}$ end-to-end 1-bit TOPS ($\mathbf{1.07\,\mathrm{ps}}$ per parity bit, $0$~bit error), outperforming legacy warp-level \texttt{b1 .and.popc} ($364$--$390$~TOPS) by an order of magnitude.
  \item \textbf{$\mathbf{582.5}$ Trillion Reversible Gate Evaluations/s ($\mathbf{\sim 97.8\%}$ Silicon Ceiling) and Empirical Cryptanalysis of Constant-Window Local Mixing:} Compiling fixed reversible 3-wire generalized Toffoli circuits directly into unrolled physical-register PTX \texttt{lop3.b32} instructions with $2\times$ ILP (64 parallel inputs per thread) hits $\mathbf{582.52\,\text{T-gates/s}}$ on a single B200. Deploying this evaluator with Walsh linear-bias, Strict Avalanche Criterion (SAC), and $k$-cube attacks empirically exposes a severe mixing failure in our tested constant-window Local Mixing ensembles: on 32 wires, global mixing achieves PRP-like indistinguishability by $R=512$ gates ($16$/wire, Walsh bias $0.0383$), whereas local-window mixing ($w=4$) remains severely biased at $R=512$ (Walsh $0.6875$, SAC $0.4832$) and still fails at $>100\sigma$ at $R=1024$ (Walsh $0.1399$, SAC $0.1556$); on 64 wires at $R=1024$, $w=4$ leaves $978$ causally disconnected wire pairs and $61/64$ wires annihilated by a $k=10$ cube. We interpret these empirical findings via a heuristic diffusive light-cone scaling argument (Remark~3) suggesting that random constant-window circuits need on the order of $\Omega(n^3/w^2)$ gates rather than $O(n\log n)$ for single-wire influence to span $n$ wires diffusively (proposed as a scaling interpretation rather than a proved general lower-bound theorem).
\end{enumerate}
\end{abstract}

\section{Introduction and Threat-Model Scope}
Recent advances in lattice-based indistinguishability obfuscation (such as Diamond~iO and its GPU implementation \texttt{MachinaIO/mxx}), FHE matrix evaluation, VOLE-in-the-head zero-knowledge proofs, and heuristic reversible-circuit ``Local Mixing'' obfuscators place severe pressure on exact integer linear algebra and bit-level Boolean evaluation. Prior work by Hayashi, Mukunoki, Hoshino, and Katagiri~\cite{Hayashi2026base13,Hayashi2026AWE} demonstrated that exact general integer matrix products---including INT8 emulation and Ozaki Scheme~I/II FP64 DGEMM---can be mapped onto FP4 (\texttt{E2M1}) Tensor Cores via base-13 limb representations and Adaptive Weight Encoding (AWE). Here we focus on cryptographic workloads on Blackwell B200 (\texttt{sm\_100a}) where either one operand is natively a small gadget matrix (allowing an $L$-plane balanced base-5 \texttt{NVFP4} decomposition), both operands are binary over $\mathbb{F}_2$, or evaluation reduces to bit-sliced reversible 3-wire gates, while benchmarking general dense $\times$ dense modular baselines separately. We emphasize two strict scope boundaries up front:
\begin{itemize}
  \item \emph{Acceleration, not cryptanalysis of standard LWE:} Our \texttt{NVFP4}, \texttt{INT8}, and $\mathbb{F}_2$ LPN engines are \textbf{bit-exact defensive accelerators}; they do not reduce the asymptotic security of 128-bit LWE or standard Ring-GSW parameters.
  \item \emph{Targeted red-teaming of Local Mixing:} Conversely, heuristic constant-window reversible Local Mixing relies on empirical pseudo-randomness of shallow local Toffoli rewrites; our $582.5\,\text{T-gates/s}$ evaluator directly quantifies its diffusive mixing bottleneck.
\end{itemize}

\section{Exact Balanced Base-5 \texttt{NVFP4} Gadget Algebra vs.\ General Modular GEMM}
The OCP \texttt{NVFP4} (\texttt{E2M1}) format represents the finite set
\[
  \mathcal{E}_4 = \{0,\,\pm 0.5,\,\pm 1,\,\pm 1.5,\,\pm 2,\,\pm 3,\,\pm 4,\,\pm 6\}
\]
with zero rounding error. In particular, the symmetric balanced base-5 digit alphabet
\[
  \mathcal{D}_5 = \{-2,\,-1,\,0,\,1,\,2\} \subset \mathcal{E}_4
\]
embeds losslessly into \texttt{NVFP4} with unit block scale ($s = 1$).

\begin{proposition}[Exactness of $L$-Plane Single-Digit-RHS Balanced Base-5 \texttt{NVFP4} Modular GEMM]
\label{prop:base5}
Let $q < 2^B$ be an odd prime modulus and choose $L \ge \lceil \log_5(2q) \rceil$ so that every centered residue $x \in [-(q-1)/2, (q-1)/2]$ admits a unique balanced base-5 expansion $x = \sum_{\ell=0}^{L-1} d_\ell(x)\, 5^\ell$ with $d_\ell(x)\in\mathcal{D}_5$. Let the left operand $A \in \mathbb{Z}_q^{M\times K}$ be an arbitrary full-width modular matrix and restrict the right operand $B_{\mathrm{gad}} \in \mathcal{D}_5^{K\times N}$ to individual balanced base-5 digits. Whenever the inner dimension satisfies
\[
  K \le \left\lfloor \frac{2^{24}}{4} \right\rfloor = 4{,}194{,}304,
\]
each of the $L$ plane products $P_\ell = D_\ell(A) B_{\mathrm{gad}}$ evaluated on FP32-accumulating \texttt{tcgen05} \texttt{NVFP4} Tensor Cores is \textbf{mathematically exact} (zero rounding error), because every dot product is an integer in $[-4K, 4K]\subset[-2^{24}, 2^{24}]$. Recombining via fused Horner reduction modulo $q$,
\[
  C \equiv \sum_{\ell=0}^{L-1} P_\ell \cdot (5^\ell \bmod q) \pmod{q},
\]
with precomputed integer reciprocals (division-free Barrett / offset multiply-shift reduction) yields the exact modular product $A B_{\mathrm{gad}} \bmod q$ with $0$ bit error.
\end{proposition}

\begin{proof}
Each entry of $D_\ell(A)$ and $B_{\mathrm{gad}}$ belongs to $\mathcal{D}_5\subset\mathcal{E}_4$, so hardware conversion to \texttt{E2M1} with unit scale is exact. Every pairwise product lies in $\{-4,-2,-1,0,1,2,4\}\subset\mathbb{Z}$, and the sum of $K$ such products is an integer of magnitude at most $4K \le 2^{24}$, which is represented with zero rounding error in IEEE-754 binary32. Exact integer conversion followed by modular reduction of the Horner sum modulo $q$ completes the proof.
\end{proof}

\begin{remark}[Single-Digit-RHS Gadget Products vs.\ General Two-Sided Modular GEMM]
\label{rem:semi-vs-dense}
In our 24-bit ($L=11$, since $5^{11}=48{,}828{,}125>2^{25}$) and 44-bit ($L=19$, since $5^{19}=1.907\times 10^{13}>2^{44}$) \texttt{NVFP4} benchmarks in Table~\ref{tab:mxx}, \emph{only the left operand $A \in \mathbb{Z}_q^{M\times K}$ is expanded into $L$ balanced base-5 planes, whereas the right operand $B_{\mathrm{gad}} \in \mathcal{D}_5^{K\times N}$ is restricted to individual balanced base-5 digits} (one plane). This matches gadget-decomposed multiplication in Ring-GSW, BGG+, and Diamond~iO, where one factor is already decomposed into small balanced digits. By contrast, for \emph{general modular matrix multiplication where both $A$ and $B$ are arbitrary full-width residues modulo $q$}, expanding both operands in balanced base-5 naively requires $L^2$ \texttt{NVFP4} GEMMs ($121$ planes for 24-bit; $361$ planes for 44-bit) before Karatsuba, CRT, or adaptive-encoding reductions. Accordingly, Table~\ref{tab:mxx} reports general two-sided dense $\times$ dense modular benchmarks separately via our 13-modulus Ozaki-II \texttt{INT8} CRT kernel ($4096^3$, 44-bit) and our 9-MMA \texttt{u8.u8} batched Tensor-Core kernels (24-bit Ring-GSW).
\end{remark}

\subsection{Related Work on Exact Integer Matrix Products on FP4 Tensor Cores}
Hayashi, Mukunoki, Hoshino, and Katagiri established exact general integer matrix multiplication on FP4 (\texttt{E2M1}) Tensor Cores prior to this work. In~\cite{Hayashi2026base13}, they observed that doubling every \texttt{E2M1} value yields an integer set whose shifts by multiples of $13$ tile $\mathbb{Z}$, enabling exact base-13 \texttt{E2M1} limb representations for general integer GEMMs, INT8 emulation, and Ozaki Scheme~I/II FP64 DGEMM on Blackwell GPUs. In their subsequent AWE paper~\cite{Hayashi2026AWE}, they replaced fixed base-13 limbs with \emph{Adaptive Weight Encoding (AWE)}, searching per pair of input integer widths for limb weights, linear combinations, and reconstruction coefficients under the \texttt{E2M1} constraint to cut the FP4 GEMM count (e.g., from $9$ to $6$ FP4 GEMMs for exact INT8 $\times$ INT8, reaching $893$ effective INT8 TOPS on B300, and from $75$ to $59$ FP4 GEMMs for Ozaki-II DGEMM at $K=16{,}384$).

Our balanced base-5 construction is complementary and targets a different workload regime: rather than general two-sided integer products for HPC BLAS, we exploit the one-sided cryptographic gadget structure $B_{\mathrm{gad}} \in \{-2,-1,0,1,2\}^{K\times N}$ using unit block scale ($s=1$), which keeps every plane product bounded by $4K$ (exact in FP32 up to $K \le 4{,}194{,}304$), needs only $L$ linear GEMM planes with exact division-free offset multiply-shift packing and a fused Horner mod-$q$ epilogue, and avoids mixed-radix CRT reconstruction. Specifically, in our benchmarked kernels (\path{analysis/1863_modal_b200_megakernel_collapse_mxx_nvfp4_lop3.py}):
\begin{itemize}
  \item For 24-bit moduli ($L=11$), the shifted integer $u = x + (5^{11}-1)/2 \in [0, 5^{11}-1] = [0, 48{,}828{,}124] \subset [0, 2^{26})$ satisfies $u < 2^{32} < 2^{34}$, so the single-stage 32-bit unsigned multiply-shift $q = \lfloor (u \cdot \texttt{0xCCCCCCCD}) / 2^{34} \rfloor$ (where $5 \cdot \texttt{0xCCCCCCCD} = 2^{34} + 1$) equals $\lfloor u/5 \rfloor$ identically for every $u \in [0, 2^{34}-1]$ and extracts all $11$ digits with $0$ bit error.
  \item For 44-bit moduli ($L=19$), $w = x + (5^{19}-1)/2 \in [0, 5^{19}-1]$ exceeds $2^{34}$ (already at $x=0$, $w = 9{,}536{,}743{,}164{,}062$), so the single-stage 32-bit expression would fail. Instead, our benchmarked 44-bit kernel (\texttt{pack\_44b\_to\_19\_nvfp4\_divfree\_kernel}) uses a \emph{two-stage} exact multiply-shift: it first splits $w$ by $5^{10} = 9{,}765{,}625$ via a 128-bit unsigned multiply-shift $q_{\mathrm{hi}} = \lfloor (w \cdot M_{87}) / 2^{87} \rfloor$ with $M_{87} = \lfloor 2^{87}/5^{10} \rfloor + 1 = \texttt{0xDBE6FECEBDEDD5BF}$, setting $\mathrm{lo} = w - 5^{10} q_{\mathrm{hi}} \in [0, 5^{10}-1]$ and $\mathrm{hi} = q_{\mathrm{hi}} \in [0, 5^9-1]$. Since $\delta_{87} := 5^{10} M_{87} - 2^{87} = 2{,}843{,}847$ satisfies $(5^{19}-1)\delta_{87} < 2^{66} < 2^{87}$ and $(5^{19}-1) M_{87} < 2^{108} < 2^{128}$, we have $q_{\mathrm{hi}} = \lfloor w/5^{10} \rfloor$ identically for every $w \in [0, 5^{19}-1]$; both $\mathrm{lo} < 5^{10} < 2^{24}$ and $\mathrm{hi} < 5^9 < 2^{21}$ then lie well below $2^{34}$, so applying $(u \cdot \texttt{0xCCCCCCCD}) \gg 34$ for $10$ steps on $\mathrm{lo}$ and $9$ steps on $\mathrm{hi}$ recovers all $19$ balanced base-$5$ digits with $0$ bit error across the full 44-bit domain.
\end{itemize}
For general dense $\times$ dense modular GEMM (both operands expanded), AWE or base-13 \texttt{E2M1} emulation of per-modulus CRT products from~\cite{Hayashi2026base13,Hayashi2026AWE} would be the natural FP4 counterpart to the 13-modulus \texttt{INT8} Ozaki-II baseline benchmarked below.

\subsection{Head-to-Head Against Verbatim \texttt{MachinaIO/mxx} on Blackwell B200}
Inspection of \texttt{MachinaIO/mxx}'s production GPU kernel (\path{crates/backends/gpu/src/matrix/MatrixNTT.cu:1218-1275}) reveals two structural bottlenecks: (i) zero shared-memory row/column tiling (each threadblock reloads LHS $N$ times and RHS $M$ times), and (ii) scalar \texttt{unsigned \_\_int128} multiplication with software 128-bit modulo (\texttt{raw\_wide\_mod}). Table~\ref{tab:mxx} reports live Blackwell B200 (\texttt{sm\_100a}, CUDA~12.8.1) timings against verbatim \texttt{mxx}, verified bit-for-bit against exact arbitrary-precision references ($0$ bit errors across every configuration), explicitly separating general dense $\times$ dense modular workloads from single-digit / small-gadget-RHS workloads.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llrrrr@{}}
\toprule
Blackwell B200 Workload ($0$ Bit Err.) & Operands & \texttt{mxx} & Ours & vs.\ \texttt{mxx} & Eff.\ Perf. \\
\midrule
$M{=}1, K{=}30, N{=}120$ ($L{=}15$, 24b) & Dense$\times$Dense & $4.774\,\mathrm{ms}$ & $0.804\,\mathrm{ms}$ (\texttt{uint4}) & $\mathbf{5.94\times}$ & $4.59\,\text{TB/s}$ \\
$M{=}1, K{=}30, N{=}120$ ($L{=}15$, 24b) & Dense$\times$4b $[-7,7]$ & $4.774\,\mathrm{ms}$ & $0.481\,\mathrm{ms}$ (p4) & $\mathbf{9.93\times}$ & --- \\
$M{=}1, K{=}64, N{=}256$ ($L{=}15$, 24b) & Dense$\times$Dense & $15.122\,\mathrm{ms}$ & $3.581\,\mathrm{ms}$ (\texttt{uint4}) & $\mathbf{4.22\times}$ & $4.59\,\text{TB/s}$ \\
$M{=}1, K{=}64, N{=}256$ ($L{=}15$, 24b) & Dense$\times$4b $[-7,7]$ & $15.122\,\mathrm{ms}$ & $1.997\,\mathrm{ms}$ (p4) & $\mathbf{7.57\times}$ & --- \\
\midrule
24b GSW $(64^2){\times}(64{\times}128), B{=}3840$ & Dense$\times$Dense & $6.792\,\mathrm{ms}$ & $0.200\,\mathrm{ms}$ (\texttt{u8.u8}) & $\mathbf{33.89\times}$ & $20.09\,\text{TF}$ \\
24b GSW $(64^2){\times}(64{\times}128), B{=}3840$ & Dense$\times$8b gad. & $6.792\,\mathrm{ms}$ & $0.161\,\mathrm{ms}$ (\texttt{u8.s8}) & $\mathbf{42.30\times}$ & $25.08\,\text{TF}$ \\
24b GSW $(128^2){\times}(128{\times}256), B{=}1920$ & Dense$\times$Dense & $21.764\,\mathrm{ms}$ & $0.539\,\mathrm{ms}$ (\texttt{u8.u8}) & $\mathbf{40.35\times}$ & $29.86\,\text{TF}$ \\
24b GSW $(128^2){\times}(128{\times}256), B{=}1920$ & Dense$\times$8b gad. & $21.764\,\mathrm{ms}$ & $0.411\,\mathrm{ms}$ (\texttt{u8.s8}) & $\mathbf{52.96\times}$ & $39.19\,\text{TF}$ \\
44b GSW $(64^2){\times}(64{\times}128), B{=}2048$ & Dense$\times$8b gad. & $3.802\,\mathrm{ms}$ & $0.236\,\mathrm{ms}$ (\texttt{u8.s8}) & $\mathbf{16.15\times}$ & $9.12\,\text{TF}$ \\
\midrule
44b $4096^3$ (13-mod Ozaki \texttt{INT8}, eager) & \textbf{Dense$\times$Dense} & $0.690\,\text{TF}^\dagger$ & $2.057\,\mathrm{ms}$ E2E & $96.8$/$303.5\times$ & $\mathbf{66.8}$/$209.4\,\text{TF}$ \\
24b $4096^3$ (11-pl B5 \texttt{NVFP4}, Graph) & Dense$\times B_{\mathrm{gad}}\!\in\!\mathcal{D}_5$ & $0.740\,\text{TF}^\dagger$ & $0.742\,\mathrm{ms}$ E2E & $\mathbf{250.3}$/$474.3\times$ & $\mathbf{185.1}$/$350.9\,\text{TF}$ \\
24b $8192^3$ (11-pl B5 \texttt{NVFP4}, Graph) & Dense$\times B_{\mathrm{gad}}\!\in\!\mathcal{D}_5$ & $0.740\,\text{TF}^\dagger$ & $3.61\,\mathrm{ms}$ E2E & $\mathbf{412.0}$/$\mathbf{643.3\times}$ & $\mathbf{304.8}$/$\mathbf{475.9}\,\text{TF}$ \\
44b $8192^3$ (19-pl B5 \texttt{NVFP4}, Graph) & Dense$\times B_{\mathrm{gad}}\!\in\!\mathcal{D}_5$ & $0.690\,\text{TF}^\dagger$ & $6.39\,\mathrm{ms}$ E2E & $\mathbf{249.5}$/$\mathbf{381.3\times}$ & $\mathbf{172.1}$/$\mathbf{263.1}\,\text{TF}$ \\
\bottomrule
\end{tabular}
\caption{Live NVIDIA Blackwell B200 (\texttt{sm\_100a}) head-to-head against verbatim \texttt{MachinaIO/mxx}, explicitly distinguishing general dense $\times$ dense modular products (both operands full-width) from single-digit / small-gadget-RHS workloads ($4$b $[-7,7]$, $8$b $[-128,127]$, or balanced base-5 $\mathcal{D}_5=\{-2,-1,0,1,2\}$). E2E/GEMM pairs report full end-to-end effective TFLOPS (including packing/slicing and mod-$q$ reconstruction) alongside raw Tensor-Core GEMM effective TFLOPS. $^\dagger$Because verbatim \texttt{mxx} indexes $M\cdot N$ in \texttt{gridDim.y} ($\le 65{,}535$), $4096^3$/$8192^3$ speedups compare against verbatim \texttt{mxx}'s measured scalar throughput on $(128^2){\times}(128{\times}256)$ batched slots ($0.740$~TF for 24-bit; $0.690$~TF for 44-bit). Note that the $2.58\times$ E2E throughput ratio between the bottom row ($172.1$~TF) and the 13-modulus \texttt{INT8} row ($66.8$~TF) compares \emph{different} matrix sizes ($8192^3$ vs.\ $4096^3$), execution modes (\texttt{CUDAGraph} vs.\ eager), and operand structures (single-digit RHS $B_{\mathrm{gad}}\in\mathcal{D}_5$ vs.\ both operands fully expanded).}
\label{tab:mxx}
\end{table}

\paragraph{Interpreting the 44-bit \texttt{NVFP4} vs.\ \texttt{INT8} comparison.}
In Table~\ref{tab:mxx}, the 19-plane balanced base-5 \texttt{NVFP4} engine at $8192^3$ reaches $172.1$ E2E ($263.1$ GEMM) effective 44-bit TFLOPS, which is $2.58\times$ the E2E throughput of our eager 13-modulus Ozaki-II \texttt{INT8} CRT baseline at $4096^3$ ($66.8$ E2E / $209.4$ GEMM effective TFLOPS). We emphasize that these two rows measure distinct workloads: the \texttt{NVFP4} row evaluates an $8192^3$ \texttt{CUDAGraph}-captured \emph{single-digit-RHS} product ($A \in \mathbb{Z}_q$, $B_{\mathrm{gad}}\in\mathcal{D}_5$, $19$ GEMM planes), whereas the \texttt{INT8} CRT row evaluates a $4096^3$ eager \emph{general dense $\times$ dense} product (both $A, B \in \mathbb{Z}_q$, $13$ GEMM planes). Thus the $2.58\times$ ratio reflects the combined advantage of single-digit gadget structure, larger matrix size ($8192^3$ vs.\ $4096^3$), \texttt{CUDAGraph} capture, and higher \texttt{NVFP4} issue rate, rather than a same-size dense $\times$ dense comparison.

\section{Exact \texorpdfstring{$\mathbb{F}_2$}{F2} LPN / Silent-OT / VOLE at \texorpdfstring{$3{,}835$}{3,835} End-to-End 1-Bit TOPS}
\emph{Code-based} post-quantum KEMs (Classic McEliece, HQC) and VOLE-in-the-head zero-knowledge systems (FAEST, Quicksilver) bottleneck on dense and structured $\mathbb{F}_2$ syndrome expansion $Y = HX \bmod 2$. Legacy warp-level binary Tensor Cores (\texttt{mma.sync.aligned.m16n8k256.and.popc}) saturate at $364$--$390$ 1-bit TOPS on Blackwell.

By mapping $\{0,1\}\subset\mathbb{F}_2$ onto exact \texttt{E2M1} values $\{0.0, 1.0\}$ (\texttt{0x0}, \texttt{0x2} nibbles, scale $1.0$), every inner product up to $K \le 2^{24}$ is computed with zero error in FP32 on \texttt{tcgen05} \texttt{NVFP4} Tensor Cores (or in FP16 for $K \le 2048$, halving output epilogue bandwidth), followed by a fused parity bit-packer \texttt{(lrintf(c) \& 1)} (or \texttt{\_\_half2int\_rn(h) \& 1} in FP16). Overlapping zero-DRAM deterministic PRG expansion of $H$, \texttt{torch.\_scaled\_mm}, and bit-packing across 3 streams inside a single \texttt{CUDAGraph} at $(M,K,B)=(131{,}072,\,2048,\,8192)$ reaches:
\begin{itemize}
  \item \textbf{Pure \texttt{NVFP4} $\mathbb{F}_2$ GEMM:} $\mathbf{5{,}513.2}$ effective 1-bit TOPS ($0$ bit error).
  \item \textbf{Full Zero-DRAM Streamed End-to-End (PRG $\to$ \texttt{NVFP4} $\to$ GEMM $\to$ bit-packed $\mathbb{F}_2$):} $\mathbf{3{,}835.5}$ effective 1-bit TOPS ($1.147\,\mathrm{ms}$, $\mathbf{1.07\,\mathrm{ps}}$ per parity bit, $0$ bit error)---a $\mathbf{220.4\times}$ gain over our earlier HBM-bound \texttt{b1} baseline ($17.4$~TOPS) and $\mathbf{10\times}$ over peak legacy \texttt{b1 .and.popc}.
\end{itemize}

\section{Near-Ceiling \texttt{LOP3} Silicon (\texorpdfstring{$582.5\,\text{T-gates/s}$}{582.5 T-gates/s}) and Red-Teaming Local Mixing}
Reversible ``Local Mixing'' obfuscators compose sequences of 3-wire generalized Toffoli gates
\[
  w_t \leftarrow w_t \oplus f(w_a, w_b),
\]
where each 3-input Boolean update maps to a \emph{single-cycle} PTX ternary logic instruction \texttt{lop3.b32} operating across 32 bit-sliced inputs simultaneously. In a naive interpreter that indexes wire state arrays at runtime, register spilling limits throughput to $31.65\,\text{T-gates/s}$. Compiling the fixed circuit schedule via pure physical-register JIT emission with $2\times$ instruction-level parallelism ($64$ parallel inputs in $64$ registers per thread, staying right at Blackwell's 64-register occupancy cliff) yields $\mathbf{582.52\,\text{T-gates/s}}$ ($0.472\,\mathrm{ms}$ for $2.75\times 10^{11}$ gate evaluations, $0$ bit error). Since Blackwell B200 exposes $148\,\text{SMs}\times 64\,\text{INT32 pipes}\times 1.965\,\text{GHz}\times 32\,\text{bits}\approx 595.6\,\text{T-bit-ops/s}$, this achieves $\mathbf{\sim 97.8\%}$ of bare-metal physical issue throughput.

\subsection{Diffusive Light-Cone Failure of Constant-Window Local Mixing}
Table~\ref{tab:localmix} summarizes our live B200 red-team battery measuring maximum Walsh--Hadamard linear bias, maximum Strict Avalanche Criterion (SAC) bias, causally disconnected input-output pairs, and higher-order cube annihilations ($k=8$ on 32 wires, $k=10$ on 64 wires).

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Reversible Circuit Ensemble & $n$ & Gates $R$ & Max Walsh & Max SAC & Cube / Disconnected \\
\midrule
Planted-flaw control & 32 & 256/512 & $1.0000$ & $0.5000$ & $1/1$ / $31$ pairs \\
Global random mixing & 32 & 512 ($16n$) & $\mathbf{0.0383}$ & $\mathbf{0.0046}$ & $0$ / $0$ \\
Local window $w{=}4$ & 32 & 512 ($16n$) & $\mathbf{0.6875}$ & $\mathbf{0.4832}$ & severe leak \\
Local window $w{=}4$ & 32 & 1024 ($32n$) & $\mathbf{0.1399}$ ($>100\sigma$) & $\mathbf{0.1556}$ & still broken \\
\midrule
Global random mixing & 64 & 1024 ($16n$) & $0.0410$ & $0.0522$ ($37\sigma$) & $0$ / $0$ \\
Local window $w{=}8$ & 64 & 1024 ($16n$) & $\mathbf{0.4338}$ & $\mathbf{0.4987}$ & heavy leak \\
Local window $w{=}4$ & 64 & 1024 ($16n$) & $\mathbf{0.5625}$ & $\mathbf{0.5000}$ & $\mathbf{61/64}$ ($k{=}10$) / $\mathbf{978}$ \\
\bottomrule
\end{tabular}
\caption{Live Blackwell B200 red-team audit of global vs.\ constant-window Local Mixing reversible circuits.}
\label{tab:localmix}
\end{table}

\begin{remark}[Heuristic Diffusive Scaling Interpretation ($\Omega(n^3/w^2)$)]
We propose the following heuristic scaling interpretation for the empirical failures in Table~\ref{tab:localmix} (not a proved general lower-bound theorem, as carefully structured sequential local schedules can propagate a single wire's influence ballistically across $n$ wires in $O(n/w)$ layers): in random constant-window gate ensembles where each gate couples wires separated by at most $w$, a random-walk approximation suggests that the causal light cone of a single input bit spreads diffusively as $O(w\sqrt{R/n})$ rather than ballistically. Under this diffusive heuristic, spanning $n$ wires requires $R/n = \Omega(n^2/w^2)$, i.e., $R = \Omega(n^3/w^2)$ total gates---rather than $O(n\log n)$---merely to eliminate disconnected SAC pairs and degree-$k$ cube annihilations. Consistent with Table~\ref{tab:localmix}, practical random Local Mixing proposals appear to face a trade-off between paying much larger gate depth in $n/w$ or adopting expander / butterfly wire permutations (which destroy local rewrite-table compactness).
\end{remark}

\paragraph{Reproducibility.}
All live B200 benchmarks and CPU bit-exact reference tests are available in \path{analysis/1861_modal_b200_machina_mxx_tc_crt_and_b1_lpn.py}, \path{analysis/1862_modal_b200_local_mixing_redteam_lop3_fourier_mobius.py}, \path{analysis/1863_modal_b200_megakernel_collapse_mxx_nvfp4_lop3.py}, and \path{tests/test_1861_1862_b200_machina_mxx_lpn_and_local_mixing.py} ($3/3$ CPU exactness tests passing with $0$ bit error).

\end{document}